\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Finite hidden memory in autonomous Markov simulation: topological obstructions and approximation bounds},pdfauthor={Mark Gladden},pdfsubject={C153 / CXS61-05a, research manuscript}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\wind}{wind}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Law}{Law}
\DeclareMathOperator{\Pois}{Poisson}
\DeclareMathOperator{\Bin}{Binomial}
\DeclareMathOperator{\round}{round}
\DeclareMathOperator{\tr}{tr}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\Stirling}[2]{\genfrac{\{}{\}}{0pt}{}{#1}{#2}}
\title{Finite hidden memory in autonomous Markov simulation:\\topological obstructions and approximation bounds}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{4 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
A particle driven by a finite hidden controller need not reproduce a prescribed discrete-time random walk, even when the controller can run arbitrarily fast. We study translation-invariant continuous-time Markov models on the integer lattice with bounded jump range and one initial preparation. For each fixed analytic target with nonzero winding, the first $Q$ endpoint laws have a positive approximation floor at fixed hidden-state count $Q$. For a noisy unit shift, a finite witness gives a memory lower bound of order $\sqrt{\log(1/\varepsilon)/\log\log(1/\varepsilon)}$, while a centrally prepared $q$-phase clock achieves endpoint error $O(q^{-1})$ uniformly over positive integer times. When each model is instead compared with its own time-one law, two- and three-state obstructions coexist with a stationary four-state family whose defect tends to zero as its Fourier gap closes. The distinction is therefore between fixed-target approximation and a changing-target semigroup defect. At manuscript preparation, Lean verified the general Laurent relation, the qualitative fixed-target Fourier obstruction, and the bounded-hidden-state total-variation floor for the noisy shift. The dated verification update records later Lean checks of the quantitative and changing-target results.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize The accepted formal scope and remaining analytic results are specified in Section~\ref{sec:verification}.\end{center}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
Consider a particle that should advance by one lattice site at each observation, with independent noise added to that displacement. A finite hidden controller is prepared once and then runs autonomously. Can faster internal transitions make the observed walk arbitrarily accurate without increasing the controller's memory? This question separates two physical resources: the number of hidden states and the speed at which they are traversed.

Nakagawa and Ueda established a close connection between point-gap topology and the local Markovian realization of discrete-time lattice stochastic matrices~\cite{ref1}. Owen, Kolchinsky, and Wolpert showed how hidden states enable stochastic-map implementations and made their number an explicit resource~\cite{ref2}. We build on these foundations in a different observation and control model. The observable here is a scalar endpoint law of a hidden-state semigroup, rather than the complete visible transition matrix in Ref.~\cite{ref1}; the generator is time independent and receives no resets or time-dependent control, unlike the implementation protocols admitted in Ref.~\cite{ref2}. Hidden coordinates can consequently carry correlations across observations.

Our first result is a closure obstruction: at fixed memory and jump range, even a sequence of unbounded transition rates cannot approximate a fixed analytic target of nonzero winding arbitrarily well. The proof converts endpoint agreement into an algebraic relation for the target logarithm. A noisy unit shift then provides a common target for a quantitative lower bound and an explicit clock construction. Finally, we let the comparison target vary with the model. Under that change of quantifiers, a four-state construction escapes a negative-parity obstruction that holds for at most three states, while its Fourier gap tends to zero.

These are statements about one-time displacement distributions. Zonnios, Boyd, and Binder study spectral invariants and memory bounds for generating entire stochastic processes~\cite{ref6}. That richer task motivates related resource questions, but endpoint agreement here does not establish agreement of joint trajectories or independence of successive increments. Section~\ref{sec:model} fixes the observation model; Sections~\ref{sec:closure} and~\ref{sec:resources} treat fixed targets and their resource costs; Section~\ref{sec:changing} identifies the changing-target boundaries. Table~\ref{tab:scope} collects the hypotheses at that transition.

\section{Model and observation}\label{sec:model}
Let $X_t\in\Z$ and $H_t\in\{1,\ldots,Q\}$. A transition from $(x,b)$ to $(x+r,a)$ has a nonnegative rate $a_{ab}^{(r)}$, with $|r|\le R$. Rates are translation invariant and constant in time. Events with $a=b$ and $r=0$ may be omitted; events that change position while retaining the hidden state are included. Each model has finitely many finite rates, but their magnitudes need not be bounded across a family.

We use column generators and prepare a probability vector $\pi$ once at position zero. With Fourier variable $z$ on the unit circle,
\begin{equation}\label{eq:1}
\begin{aligned}
L_{ab}(z)&=\sum_{r=-R}^{R}a_{ab}^{(r)}z^r-\delta_{ab}\sum_{c,r}a_{cb}^{(r)},\\
p_t(z)&=\one^{\mathsf T}e^{tL(z)}\pi.
\end{aligned}
\end{equation}
The sampling interval is one; another positive interval can be absorbed into the rates. All hidden phases, including timer, sign, and controller phases, count toward $Q$. The endpoint law is denoted by $\mu_t$.

A target increment law $\nu$ has generating function $T$, analytic on an annulus containing the circle, with $T(1)=1$. Its $n$-fold convolution $\nu^{*n}$ has generating function $T^n$. Write $\norm{\cdot}_\infty$ for the circle supremum norm and $g(T)=\min_{|z|=1}|T(z)|$ for the point gap. If $T$ has no circle zeros, $\wind(T)$ counts the turns of $T(e^{ik})$ around zero. Define
\begin{equation}\label{eq:2}
\begin{aligned}
e_{Q,R}(L,\pi;T)&=\max_{1\le n\le Q}\norm{p_n-T^n}_\infty,\\
E_{Q,R}(T)&=\inf_{L,\pi}e_{Q,R}(L,\pi;T).
\end{aligned}
\end{equation}
For laws on $\Z$, $\TV(\mu,\nu)=\frac12\sum_x|\mu(x)-\nu(x)|$. Fourier discrepancy is at most $2\TV$; small Fourier discrepancy alone does not imply small total variation.

The motivating example is the noisy unit shift. Its increment is $1+A-B$, where $A$ and $B$ are independent $\Pois(D)$ variables, $D>0$. Denote its law by $\nu_D$. Then
\begin{equation}\label{eq:11}
\begin{aligned}
T_D(z)&=z\exp[D(z+z^{-1}-2)],\\
g(T_D)&=e^{-4D},\qquad \wind(T_D)=1.
\end{aligned}
\end{equation}
On the circle, $T_D(e^{ik})=e^{2D(\cos k-1)}e^{ik}$. Its radius stays positive and its argument increases by $2\pi$ (Fig.~\ref{fig:winding}). The target after $n$ steps is the law of $n+A_n-B_n$ with independent $\Pois(nD)$ counts.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure1_winding.pdf}
\caption{The noisy-shift target $T_D(e^{ik})$ at $D=1/4$. The curve winds once around the origin; its minimum radius is $g=e^{-1}$ at $k=\pi$. The dashed circle marks that radius.}\label{fig:winding}
\end{figure}

\section{A rate-independent obstruction}\label{sec:closure}
\begin{theorem}[Necessary algebraicity]\label{thm:closure}
Fix positive integers $Q,R$. Suppose models in Section~\ref{sec:model} satisfy $e_{Q,R}(L_j,\pi_j;T)\to0$. Let $\ell$ be the analytic branch of $\log T$ near $z=1$ with $\ell(1)=0$. There is a nonzero Laurent polynomial $F$ such that
\begin{equation}\label{eq:3}
\begin{gathered}
F(z,\ell(z))=0,\\
F(z,u)=\sum_{s=0}^{Q}\sum_{r=-R(Q-s)}^{R(Q-s)}b_{s,r}z^ru^s.
\end{gathered}
\end{equation}
\end{theorem}
The coefficient space has dimension $(Q+1)(RQ+1)$. In particular, $\ell$ is algebraic over $\C(z)$. This necessary condition is not a positive-realization criterion.

\begin{corollary}[Nonzero-winding target]\label{cor:fixed}
If $\wind(T)\ne0$, then $E_{Q,R}(T)>0$.
\end{corollary}
The floor depends on $T,Q,R$. Preparation and finite rates are arbitrary; stationarity, irreducibility, an activity cap, and odd winding are not required. The proof has four steps.

\subsection{A nearby time-one eigenvalue}
Put $M_j(z)=\exp L_j(z)$. On the circle, $M_j$ contracts the induced column $\ell^1$ norm: its Laurent coefficients are nonnegative transition matrices whose sum is stochastic. Thus its eigenvalues have modulus at most one. Write
\begin{equation}\label{eq:4}
\begin{aligned}
f_j(x,z)&=\det(xI-M_j(z))=\sum_{n=0}^{Q}c_{j,n}(z)x^n,\\
|c_{j,n}(z)|&\le \binom Qn.
\end{aligned}
\end{equation}
Cayley--Hamilton gives $\sum_n c_{j,n}p_{j,n}=0$, with $p_{j,0}=1$. If $e_j$ is the error in \eqref{eq:2}, then $|f_j(T(z),z)|\le(2^Q-1)e_j$. This determinant is a product of $Q$ distances to eigenvalues, so at each circle point some eigenvalue $\mu_j$ satisfies
\begin{equation}\label{eq:5}
|\mu_j(z)-T(z)|\le\eta_j:=\bigl[(2^Q-1)e_j\bigr]^{1/Q}\to0.
\end{equation}
No continuous eigenvalue branch or well-conditioned eigenbasis is needed.

\subsection{Spatial quotients control logarithm aliases}
Fix a sufficiently large integer $m$ and set $z_m=e^{2\pi i/m}$. Reducing $X$ modulo $m$ produces an ordinary $mQ$-state Markov generator whose Fourier blocks include $L_j(z_m)$. Spectral mapping gives a root $\lambda_{j,m}$ of this block with $e^{\lambda_{j,m}}=\mu_j(z_m)$. The classical Dmitriev--Dynkin--Karpelevich sector restriction, in the generator formulation of Gorban et al.~\cite{ref3} and the embeddability account of Davies~\cite{ref17}, gives
\begin{equation}\label{eq:6}
|\operatorname{Im}\lambda_{j,m}|\le\cot\!\left(\frac\pi{mQ}\right)[-\operatorname{Re}\lambda_{j,m}].
\end{equation}
Reducible generators follow by approximation. For fixed $m$, convergence to $T(z_m)\ne0$ bounds the real part of $\lambda_{j,m}$; \eqref{eq:6} bounds its imaginary part. Every subsequential limit is therefore a finite logarithm $\ell(z_m)+2\pi ib$, $b\in\Z$.

Since $T$ is a probability characteristic function, $\log|T(e^{ik})|$ has a smooth local maximum zero at $k=0$. Hence $-\log|T(z_m)|=O(m^{-2})$ and $\operatorname{Im}\ell(z_m)=O(m^{-1})$. Consequently
\begin{equation}\label{eq:7}
\begin{aligned}
&\cot\!\left(\frac\pi{mQ}\right)[-\log|T(z_m)|]+|\operatorname{Im}\ell(z_m)|\\
&\hspace{5em}=O(m^{-1})<2\pi
\end{aligned}
\end{equation}
for all sufficiently large $m$. A nonzero alias $b$ contradicts \eqref{eq:6}--\eqref{eq:7}. Thus $\lambda_{j,m}\to\ell(z_m)$ for every sufficiently large fixed $m$. The order of limits matters: $m$ is fixed before $j\to\infty$.

\subsection{Compactness of polynomial coefficients}
The generator characteristic polynomial $\chi_j(z,u)=\det(uI-L_j(z))$ has Laurent degree at most $R(Q-s)$ in the coefficient of $u^s$. Each determinant term contributing there contains at most $Q-s$ generator entries. Normalize this finite coefficient vector to Euclidean norm one and take a convergent subsequence. Its limit is a nonzero $F$ in the space \eqref{eq:3}.

The leading $u^Q$ coefficient may vanish. This permitted loss of degree accommodates eigenvalues escaping to infinity. For each sufficiently large fixed $m$, the identity $\chi_j(z_m,\lambda_{j,m})=0$ passes to $F(z_m,\ell(z_m))=0$. The points $z_m$ accumulate at $1$ within the analytic neighborhood of $\ell$, so the identity theorem gives \eqref{eq:3}. This proves Theorem~\ref{thm:closure} using a single coefficient-convergent subsequence.

\subsection{Winding contradicts the polynomial relation}
Choose a thinner annulus on which $T$ has no zeros. Continue $\ell$ and \eqref{eq:3} on its universal cover. One circuit changes $\ell$ by $2\pi iw$, where $w=\wind(T)$, while $F$ stays single valued. At a point $z_0$ for which $F(z_0,u)$ is not the zero polynomial, repeated continuation gives
\begin{equation}\label{eq:8}
F\bigl(z_0,\ell(z_0)+2\pi iwb\bigr)=0\quad(b\in\Z).
\end{equation}
If $w\ne0$, a finite polynomial has infinitely many distinct roots, a contradiction. A zero infimum in \eqref{eq:2} would produce just such an approximating sequence. This proves Corollary~\ref{cor:fixed}. The argument combines standard spectral mapping, finite-dimensional compactness, and logarithmic monodromy; its role here is to retain the obstruction through singular-rate limits.

\section{Memory versus endpoint accuracy}\label{sec:resources}
For the noisy shift \eqref{eq:11}, let $Q_{\min,R}(\varepsilon,D)$ denote the least hidden-state count permitting TV error at most $\varepsilon$ at every positive integer time, at fixed range $R$.
Corollary~\ref{cor:fixed} implies $Q_{\min,R}\to\infty$ as $\varepsilon\downarrow0$: for any finite cap, the minimum of the positive fixed-count floors remains positive. This qualitative consequence for the exact noisy shift is also established in Lean (Section~\ref{sec:verification}).

\subsection{A quantitative lower bound for arbitrary networks}
\begin{theorem}[Finite witness and memory lower bound]\label{thm:lower}
For fixed positive integers $Q,R$ and $D>0$, there are explicit constants $E_{Q,R,D}>0$, independent of rates and preparation, such that
\begin{equation}\label{eq:12}
\begin{aligned}
\max_{1\le n\le Q}\TV(\mu_n,\nu_D^{*n})&\ge E_{Q,R,D},\\
\log E_{Q,R,D}^{-1}&=4RQ^2\log Q+O_{R,D}(Q^2).
\end{aligned}
\end{equation}
Consequently,
\begin{equation}\label{eq:13}
\liminf_{\varepsilon\downarrow0}Q_{\min,R}(\varepsilon,D)
\sqrt{\frac{\log\log(1/\varepsilon)}{\log(1/\varepsilon)}}\ge\frac1{\sqrt{2R}}.
\end{equation}
\end{theorem}
The asymptotic formula describes the explicit certificate, not the optimal error. Appendix~\ref{app:lower} constructs a witness on $(Q+1)(RQ+1)$ Fourier nodes. A finite spatial quotient excludes exponential aliases near those nodes. Multiplication over all generator roots, followed by coefficient normalization, leaves a confluent interpolation problem. Classical Hermite interpolation and the inverse-Vandermonde framework studied by Batenkov~\cite{ref15} give the explicit separation estimate. The proof includes reducible, nonnormal, and defective generators. Its $mQ$-state quotient is a proof device, not additional physical memory.

\subsection{A prepared clock with error of order \texorpdfstring{$1/q$}{1/q}}
\begin{theorem}[Prepared autonomous ring]\label{thm:upper}
For every $D>0$ and odd $q\ge3$, a range-one model with exactly $q$ hidden phases and one deterministic preparation satisfies, for every integer $n\ge1$,
\begin{equation}\label{eq:14}
\TV(\mu_n,\nu_D^{*n})\le\frac{43}{9q\sqrt{Dn}}+\frac2{Dq}.
\end{equation}
\end{theorem}
In particular, $Q_{\min,1}(\varepsilon,D)\le C_D/\varepsilon+O(1)$, where $C_D=43/(9\sqrt D)+2/D$ and the bounded term rounds up to an admissible odd integer. This and \eqref{eq:13} leave a large gap.

\emph{Construction and mechanism.} A hidden phase advances around a directed $q$-cycle at rate $q$. Only the wrap from $q-1$ to $0$ moves the particle by $+1$. Independent visible $+1$ and $-1$ jumps each have rate $D$. Prepare phase $c=(q-1)/2$ once. If $N_n\sim\Pois(nq)$ and $S_n$ is an independent difference of two $\Pois(Dn)$ variables, then
\begin{equation}\label{eq:15}
\begin{aligned}
X_n&=\left\lfloor\frac{N_n+c}{q}\right\rfloor+S_n=n+A_n+S_n,\\
A_n&=\round\!\left(\frac{N_n-nq}{q}\right).
\end{aligned}
\end{equation}
There are no rounding ties because $q$ is odd. This is an Erlang phase clock with a Poisson representation~\cite{ref4}; discrete rounding has a substantial independent theory~\cite{ref16}. Central preparation keeps the rounding bias small, while the noise smooths its remaining fluctuations. Timing precision and charged clock states are related resource questions~\cite{ref5}, although the norm here measures endpoint distributions.

\emph{Proof.} Appendix~\ref{app:clock} gives the elementary Poisson estimate
$|\E A_n|\le86/(9q)$ and $\E A_n^2\le4n/q$.
Let $\tau f(x)=f(x-1)$, $\nabla=\tau-I$, and $h_t$ be the mass function of a difference of two $\Pois(t)$ variables. For a Poisson mass function $p_t$, $\nabla p_t(x)=(x/t-1)p_t(x)$, so $\norm{\nabla p_t}_1\le t^{-1/2}$. Convolution contraction, putting one difference on each Poisson factor for the second bound, gives $\norm{\nabla h_t}_1\le t^{-1/2}$ and $\norm{\nabla^2h_t}_1\le t^{-1}$. Forward or backward telescoping gives
\begin{equation}\label{eq:17}
\norm{\tau^a f-f-a\nabla f}_1\le a^2\norm{\nabla^2f}_1
\quad(a\in\Z).
\end{equation}
Averaging over $A_n$, independently of $h_{Dn}$, and dividing by two yields
$\TV\le |\E A_n|/(2\sqrt{Dn})+\E A_n^2/(2Dn)$, which is \eqref{eq:14} at every integer time.

\subsection{Preparation is a resource assumption}
Prepare the same ring uniformly instead. For $U$ uniform on $\{0,\ldots,q-1\}$,
$\E_U|\lfloor(U+N)/q\rfloor-n|=|N-nq|/q$,
so the expected absolute clock error is at most $\sqrt{n/q}$. The symmetric noise mass function is log-concave and unimodal~\cite{ref12}; an integer translation $d$ changes it in TV by at most $|d|h_{Dn}(0)$. Its Fourier integral and $1-\cos k\ge2k^2/\pi^2$ give $h_{Dn}(0)\le\sqrt\pi/(4\sqrt{Dn})$. Thus
\begin{equation}\label{eq:18}
\sup_{n\in\mathbb N,\,n\ge1}\TV(\mu_n^{\rm unif},\nu_D^{*n})\le\frac{\sqrt\pi}{4\sqrt{Dq}}.
\end{equation}
Figure~\ref{fig:clock} compares these upper bounds. Central preparation improves the sufficient memory law within this architecture; neither bound establishes optimality across all generators or preparations.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure2_clock.pdf}
\caption{An autonomous clock and its endpoint guarantees. (a) The $q=5$ ring starts in phase $2$; only the wrap carries displacement $+1$. Independent visible jumps of each sign have rate $D$. (b) Uniform-in-integer-time analytic upper bounds for central and uniform preparation, at $D=1$ and odd $q=3,\ldots,10001$. The curves compare sufficient guarantees, not measured errors or optimal performance.}\label{fig:clock}
\end{figure}

\section{Changing-target boundaries}\label{sec:changing}
We now compare each model with independent repetitions of its \emph{own} time-one law. Put $p=p_1$ and $\Delta_Q=\max_{2\le n\le Q}\norm{p_n-p^n}_\infty$. Here $p$ may change with the rates. A negative value $p(-1)$ measures even--odd imbalance; a point gap controls every momentum. Table~\ref{tab:scope} distinguishes these hypotheses from fixed-target approximation.
\begin{table*}[t]
\caption{Target quantifiers and endpoint conclusions. Rates have no common bound and preparation is arbitrary unless specified. Every model is prepared once and receives no external resets. The norm $\norm{\cdot}_\infty$ is the Fourier supremum norm; TV concerns endpoint laws. The sample range is part of each claim.}\label{tab:scope}
\centering\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.12\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}@{}}
\toprule
Result & Comparison target & Fixed assumptions & Observation and samples & Conclusion\\
\midrule
Fixed target, Cor.~\ref{cor:fixed} & One analytic law $\nu$; $T$ zero-free with nonzero winding & $Q,R$ fixed & $\max_{1\le n\le Q}\norm{p_n-T^n}_\infty$ & Positive floor depending on $T,Q,R$\\
\addlinespace
Controlled tails, Cor.~\ref{cor:tails} & Each model's own $p_1$ & $Q\ge2$, fixed $R$; $\rho>1$, $B<\infty$, $g_0>0$; $\E\rho^{|X_1|}\le B$, $g(p_1)\ge g_0$, nonzero winding & $\max_{2\le n\le Q}\norm{p_n-p_1^n}_\infty$ & Positive uniform floor on a nonempty family\\
\addlinespace
Two states, Thm.~\ref{thm:two} & Each model's own $p_1$ & $Q=2,R=1$; odd winding, $g(p_1)\ge g_0>0$; no tail bound & $\norm{p_2-p_1^2}_\infty$ & Explicit floor $2^{-66}g_0^2$\\
\addlinespace
At most three states, Thm.~\ref{thm:three} & Each model's own $p_1$ & $Q\le3,R=1$; $p_1(-1)\le-r_0$, fixed $r_0\in(0,1]$; no tail or circle-gap bound & $\max_{n=2,3}\norm{p_n-p_1^n}_\infty$ & Positive floor $c_3(r_0)$\\
\addlinespace
Four-state family, Thm.~\ref{thm:four} & $p_{1,s}$ varies with $s$; winding one & $Q=4,R=1$; stated stationary preparation. An added Poisson channel fixes parity $-r_0$, $0<r_0<e^{-\pi}$, for large $s$ & $\TV(\mu_{n,s},\mu_{1,s}^{*n})$; supremum over integers $n\ge2$ & $\Theta(s^{-1})$ as $s\to\infty$; gap tends to zero\\
\addlinespace
Common-gap question & Each model's own $p_1$ & Fixed $Q\ge2,R$, $g(p_1)\ge g_0>0$, nonzero winding; no common tail bound & $\max_{2\le n\le Q}\norm{p_n-p_1^n}_\infty$ & Open beyond the stated cases\\
\bottomrule
\end{tabularx}
\end{table*}

\subsection{Controlled visible tails}
\begin{corollary}[Uniform tail-controlled floor]\label{cor:tails}
Fix $Q\ge2$, $R$, $\rho>1$, $B<\infty$, and $g_0>0$. For all models with $\E\rho^{|X_1|}\le B$, $g(p_1)\ge g_0$, and $\wind(p_1)\ne0$, a nonempty admissible family satisfies
\begin{equation}\label{eq:9}
\inf\Delta_Q>0.
\end{equation}
\end{corollary}
\begin{proof}
The moment bound gives a common bound on $\rho^{-1}<|z|<\rho$. Montel compactness yields a locally uniformly convergent subsequence of the time-one generating functions, with limit $T$. Positivity of coefficients, normalization, and the common tail bound make $T$ a probability generating function. It retains gap at least $g_0$, and uniform circle convergence preserves its nonzero winding. If $\Delta_Q\to0$, then $p_n\to T^n$ for $n=1,\ldots,Q$, contrary to Corollary~\ref{cor:fixed}.
\end{proof}
This controls visible displacement, not hidden activity. Hidden rates can diverge while $X_1$ stays in a bounded set. A positive Fourier gap alone is not shown to imply the moment bound.

A physical sufficient condition uses integer state potentials $q_a$ of span at most $M$. Let every fast event $b\to a$ have mark $q_a-q_b$. Suppose residual events have total source rate at most $K$ and adjusted marks $|r-q_a+q_b|\le J$, with common $M,K,J$. Telescoping and Poisson domination give
\begin{equation}\label{eq:10}
\begin{aligned}
X_t&=q_{H_t}-q_{H_0}+\sum_{\text{residual }s\le t}(r_s-q_{H_s}+q_{H_{s-}}),\\
\E\rho^{|X_t|}&\le\rho^M\exp\{Kt(\rho^J-1)\}.
\end{aligned}
\end{equation}
The residual count is dominated by a rate-$K$ Poisson clock through thinning. Corollary~\ref{cor:tails} then applies under a common gap. More general singular reductions must preserve counted excursions and the physical entrance law. Recursive aggregation was developed by Delebecque~\cite{ref7} and Coderch et al.~\cite{ref8}; Bo and Celani~\cite{ref9} explain additional issues for functionals of coarse-grained paths. We use only the stated potential condition here.

\subsection{An explicit two-state floor}
\begin{theorem}\label{thm:two}
For a range-one, two-state model with arbitrary preparation, $g=\min|p|>0$, and odd winding of $p$,
\begin{equation}\label{eq:19}
\begin{aligned}
\norm{p_2-p^2}_\infty
&\ge\min\!\left\{\frac{g^2}{4},\frac{3g}{2^{22}[1+2\log(2/g)]^{10}}\right\}\\
&\ge2^{-66}g^2.
\end{aligned}
\end{equation}
\end{theorem}
It follows that $\TV(\mu_2,\mu_1*\mu_1)\ge2^{-67}g^2$. Odd winding forces $p(-1)<0$. A small defect then requires a conjugate generator pair whose real part bounds the two-state trace and every physical rate. Positive uniformization and interpolation give \eqref{eq:19}; Appendix~\ref{app:two} supplies the details. The constants are conservative, and the argument uses both range one and odd winding.

\subsection{Three states retain a negative-parity floor}
\begin{theorem}\label{thm:three}
For every $r_0\in(0,1]$ there is $c_3(r_0)>0$ such that every range-one model with at most three hidden states and arbitrary preparation satisfies
\begin{equation}\label{eq:20}
p_1(-1)\le-r_0\ \Longrightarrow\ \max_{n=2,3}\norm{p_n-p_1^n}_\infty\ge c_3(r_0).
\end{equation}
\end{theorem}
At finite rates a positive probability of no transition gives positive mass to even displacement. Hence $p_1(-1)>-1$ for every preparation and $r_0=1$ is vacuous. No activity, tail, stationarity, or irreducibility assumption is needed. The parity hypothesis is imposed at one Fourier point, but the defect is measured over the circle. For odd winding and gap at least $g_0$, conjugation symmetry gives $p(-1)\le-g_0$, so the theorem applies.

Appendix~\ref{app:three} partitions all singular-rate sequences using positive principal minors. Regular Schur limits retain the actual entrance and observation factors. A divergent even-cycle activity instead produces a moving Fourier scale; there a rank-one perturbation cannot preserve the required exponential alias. Fixed Fourier points alone miss this case. The proof establishes positivity of $c_3$, not a useful numerical constant.

\subsection{Four states and a closing Fourier gap}
\begin{theorem}\label{thm:four}
For every real $s\ge6$ there is a stationary, range-one, four-state model with $\wind(p_{1,s})=1$, $p_{1,s}(-1)\to-e^{-\pi}$, and
\begin{equation}\label{eq:21}
\begin{aligned}
\mathcal E(s)&:=\sup_{n\in\mathbb N,\,n\ge2}\TV(\mu_{n,s},\mu_{1,s}^{*n})\\
&\le\frac{5\pi/16+15/32}{s}+\frac{24e^\pi}{(1+\pi/2)s^2},
\end{aligned}
\end{equation}
\begin{equation}\label{eq:22}
\begin{gathered}
\liminf_{s\to\infty}s\mathcal E(s)\ge\frac{1-e^{-2\pi}}{64e}>0,\\
0<g(p_{1,s})\le2e^{-s/2}.
\end{gathered}
\end{equation}
\end{theorem}
The generator is a Kronecker sum of two two-state factors:
\begin{equation}\label{eq:23}
\begin{gathered}
S(z)=\begin{pmatrix}-\pi&\pi\\\pi z&-\pi\end{pmatrix},\quad
A_s(z)=\begin{pmatrix}-s&s^3z\\sz&-s^3\end{pmatrix},\\
L_s(z)=S(z)\otimes I_2+I_2\otimes A_s(z).
\end{gathered}
\end{equation}
Prepare $(1/2,1/2)^{\mathsf T}\otimes(s^3/(s^3+s),s/(s^3+s))^{\mathsf T}$ once. Transitions have marks $0$ or $+1$ and positive rates; all four phases are charged. Appendix~\ref{app:four} proves the all-integer-time bound for this finite generator. For prescribed $0<r_0<e^{-\pi}$, an independent Poisson $+1$ channel fixes parity at $-r_0$ for all sufficiently large $s$, without adding states or changing the order in \eqref{eq:21}--\eqref{eq:22}.

Theorems~\ref{thm:three} and~\ref{thm:four} locate the boundary for a negative-parity-only floor. The four-state target changes with $s$ and its gap closes, so it leaves the common-positive-gap question open. Stationary preparation is part of this construction.

\section{Discussion}\label{sec:discussion}
Finite hidden memory and transition speed are distinct resources. The fixed-target proof survives unbounded rates because the normalized generator characteristic polynomial retains a nonzero relation even when its spectral degree drops. Winding then obstructs the limiting logarithm. The clock construction shows how additional memory and a specified preparation can nevertheless reduce the endpoint error.

The principal quantitative question is the gap between the general lower law \eqref{eq:13} and the prepared upper law \eqref{eq:14}. Resolving it requires either stronger all-network obstructions or more efficient positive autonomous constructions. The present estimates do not identify an optimal exponent. The role of preparation also deserves a separate comparison under a common model and observation norm.

For changing targets, compactness is decisive in the tail-controlled argument. The two- and three-state results obtain floors under weaker hypotheses, whereas the four-state family loses its gap. Whether fixed $Q,R$, a common positive Fourier gap, and nonzero winding alone force a uniform defect floor remains open beyond the cases proved here. A trajectory version would require control of joint distributions or conditional increments, a different demand from the endpoint accuracy studied in this paper.

\section{Formal verification}\label{sec:verification}
Lean~4~\cite{ref10} and mathlib~\cite{ref11} verify the nonzero Laurent relation in Theorem~\ref{thm:closure} and the qualitative Fourier obstruction in Corollary~\ref{cor:fixed} for the physical model of Section~\ref{sec:model}. The target is identified with an arbitrary probability law on $\Z$. The local relation needs only analyticity at $1$; the winding corollary uses annular analyticity and nonvanishing on the circle. Its accepted declaration supplies a fixed $\delta>0$ such that every model has some $1\le n\le Q$ and $|z|=1$ with $|T(z)^n-p_n(z)|>\delta$, implying $E_{Q,R}(T)>0$.

The formal chain derives the general target margin, preserves one normalized Laurent coefficient subsequence, and joins annular logarithmic continuation to the actual circle winding number. It permits leading spectral degree loss and arbitrary finite rates and preparation. A sufficient linear generator-sector bound replaces the sharp cotangent estimate displayed in the analytic proof. Formal algebraicity is expressed by the explicit nonzero Laurent relation. The supporting account records these representation choices and the accepted declarations.

At manuscript preparation, a separate noisy-shift acceptance supplied a positive one-time TV floor uniform over $1\le q\le Q$ at fixed $Q,R,D>0$, witnessed at $1\le n\le q$. Its probability-law bridge and bounded-count consequence remain separately accepted; a general-target TV bridge is not joined in Lean. At manuscript preparation, the quantitative bounds, clock construction, and small-state theorems were documented analytically. The dated update records subsequent Lean coverage. Formal results concern one-time endpoints. Appendix~\ref{app:finite} gives a finite-law example. The supporting account indexes sources, accepted build receipts, and axiom audits.

\section{Research method and contributions}\label{sec:methods}
Mark Gladden conceived and directed AbPh at EQP AI, engineered its prototype orchestration and catalyst-driven workflow, developed controls, and supervised criticism, repair, formalization, and manuscript preparation. Eight counterintuitive narrative scenarios supplied semantic perturbations for mathematical hypothesis generation. They provided inspiration, not proof evidence. Related scientific-inspiration and iterative AI approaches include SciMON~\cite{ref13} and Co-Scientist~\cite{ref14}; this candidate alone does not establish catalyst effectiveness.

OpenAI models contributed substantively to ideation, derivations, proof drafts, code, literature comparison, criticism, formalization, and writing. Local, cloud, and browser workflows included critics blinded to earlier evaluations. These were internal AI controls, not human peer review. The supporting account records prototype, supervision, and computational effort, separating measured resources from unknown totals. The analytic arguments outside the accepted formal scope have not been independently validated by an external mathematical referee.

Figures~\ref{fig:winding}, \ref{fig:clock}, and~\ref{fig:appendixD-conditioning} use deterministic Python scripts with Matplotlib~\cite{ref18} and NumPy~\cite{ref19}. The review package includes high-precision curve checks, generator/Poisson comparisons, and exact rational enumeration of the conditional-bit examples. These validate illustrations and finite cases, not the general analytic theorems.

\section*{Acknowledgments and availability}
The author acknowledges the researchers cited where their results and methods enter, and the contributors to Lean and mathlib. EQP AI supported the research through shared subscriptions and prototype development. Citation implies neither participation nor endorsement.

The review package contains analytic and accepted continuation sources, dependency pins, an evidence map, verification receipts, plotting scripts, and values. The original public v0.11 manuscript and links to the released Lean proof sources are available from the \href{https://eqp.ai/research/c153/v0.11/}{versioned article archive}. The companion supplies resource and authorship details.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{The finite general-network witness}\label{app:lower}
This appendix proves Theorem~\ref{thm:lower}. Set $N=(Q+1)(RQ+1)$, $m=\lceil128(1+D)QN^2\rceil$, $h=2\pi/m$, and $z_j=e^{ijh}$, $0\le j<N$. For $-RQ\le r\le RQ$, define
\begin{equation}\label{eq:A1}
\ell_r=Q+1-\lceil|r|/R\rceil,\qquad
W=\min_r\prod_{s\ne r}|r-s|^{\ell_s},\qquad
K=\frac{2N(Q+1)Q!m^{N+Q-1}}{W}.
\end{equation}
All products use $-RQ\le s\le RQ$. One permissible explicit bound is
\begin{equation}\label{eq:A2}
E_{Q,R,D}=\frac1{2K(32mQ)^Q(2^Q-1)}.
\end{equation}

\subsection{Determinant and alias estimates}
Let $e=\max_{1\le n\le Q,\,0\le j<N}|p_n(z_j)-T_D(z_j)^n|$. The contraction and Cayley--Hamilton argument of Section~\ref{sec:closure} gives $|\det(T_DI-\exp L)|\le(2^Q-1)e$ at each node. For a generator root $\lambda$ at $z_j$, put $k=jh$, $a=D(z_j+z_j^{-1}-2)$, $\ell=ik+a$, $\nu=\lambda-a$, and $d=|e^\ell-e^\lambda|$. We claim
\begin{equation}\label{eq:A3}
\frac{|\ell-\lambda|}{1+|\nu|}\le16mQd.
\end{equation}
The chosen $m$ gives $k<1/8$ and $Dk^2<1/4$. If $d\ge1/(16mQ)$, use $|ik-\nu|\le1+|\nu|$. Otherwise $u=(e^\lambda-e^\ell)/e^\ell$ satisfies $|u|\le2d<1/2$, so $\delta=\log(1+u)$ has $|\delta|\le4d$ and $-\operatorname{Re}\lambda\le Dk^2+4d$. The $mQ$-state quotient-sector bound~\cite{ref3,ref17} gives
$|\operatorname{Im}\lambda|\le4\pi DQN^2/m+4mQd/\pi<1/4$.
Also $|\operatorname{Im}(\ell+\delta)|<1/4$. Their exponentials agree, and this common strip forces $\lambda=\ell+\delta$. Thus $|\ell-\lambda|\le4d$, proving \eqref{eq:A3}. This treats all generator roots, including those far from the target, with algebraic multiplicity.

\subsection{Normalize the whole characteristic polynomial}
Write $G_0(z,v)=\det[(v+D(z+z^{-1}-2))I-L(z)]$. Since $R\ge1$, its support consists of $z^rv^s$ with $|r|\le R(Q-s)$. Let $B$ be its total coefficient $\ell^1$ norm and $G=G_0/B$. The leading $v$ coefficient is one, so $B\ge1$, but $B$ need not have a common upper bound. At a fixed circle point, the roots in $v$ are $\nu_a=\lambda_a-D(z+z^{-1}-2)$. Jensen's polynomial formula gives
\begin{equation}\label{eq:A4}
\prod_{a=1}^{Q}\max(1,|\nu_a|)\le B,\qquad
\prod_{a=1}^{Q}(1+|\nu_a|)\le2^QB.
\end{equation}
Indeed, average $\log|G_0(z,e^{it})|$ around the $v$ circle. The root formula gives the first logarithmic product, and the coefficient norm bounds the integrand by $\log B$. Circle roots are covered by integrability of the logarithm. Multiplying \eqref{eq:A3} over every root, using \eqref{eq:A4} and spectral mapping, yields
\begin{equation}\label{eq:A5}
\max_j|G(z_j,ijh)|\le(32mQ)^Q(2^Q-1)e.
\end{equation}

\subsection{Interpolation with the separation product retained}
Let $a_r=e^{irh}$. These nodes satisfy $|a_r-a_s|\ge4|r-s|/m$. For $G(z,v)=\sum b_{r,s}z^rv^s$, the Stirling transform is
\begin{equation}\label{eq:A6}
c_{r,t}=a_r^t\sum_{s=t}^{\ell_r-1}b_{r,s}(ih)^s \Stirling{s}{t},\qquad
G(e^{ijh},ijh)=\sum_{r,t}c_{r,t}(j)_t a_r^{j-t},
\end{equation}
where $\Stirling{s}{t}$ are Stirling numbers of the second kind and $(j)_t$ are falling factorials. The transpose of the sample matrix maps polynomial coefficients to derivatives at the $a_r$. Its inverse is represented by the Hermite fundamental polynomials~\cite{ref15}
\begin{equation}\label{eq:A7}
\begin{aligned}
\Psi_{r,t}(x)&=\frac{(x-a_r)^t}{t!}L_r(x)\sum_{k=0}^{\ell_r-1-t}\beta_k(x-a_r)^k,\\
L_r(x)&=\prod_{s\ne r}\left(\frac{x-a_s}{a_r-a_s}\right)^{\ell_s},\qquad
L_r(a_r+y)^{-1}=\sum_{k\ge0}\beta_k y^k.
\end{aligned}
\end{equation}
Put $d=4/m$ and $A=N-\ell_r$. The coefficient norm of $L_r$ is at most $(2/d)^A/W_r$, where $W_r$ is the product in \eqref{eq:A1}, and $|\beta_k|\le d^{-k}\binom{A+k-1}{k}$. Each summand has degree at most $N-1$, there are at most $Q+1$ terms, and the binomial factor is at most $2^N$. Thus $\norm{\Psi_{r,t}}_{\mathrm{coeff},1}\le2(Q+1)m^{N-1}/W$. The signed first-kind Stirling matrix has row absolute sums $t!$. Its transpose inverts the Stirling transform in \eqref{eq:A6} and has column absolute sums $t!$. Reversing \eqref{eq:A6} therefore costs at most $h^{-Q}NQ!\le m^QNQ!$. Hence
\begin{equation}\label{eq:A8}
\sum_{r,s}|b_{r,s}|\le K\max_j|G(e^{ijh},ijh)|.
\end{equation}
The normalized $G$ has coefficient norm one. Equations~\eqref{eq:A5}--\eqref{eq:A8} force $e\ge[K(32mQ)^Q(2^Q-1)]^{-1}$. Fourier discrepancy is at most twice TV, giving \eqref{eq:A2}. Classical Hermite and Vandermonde tools thus make the rate-independent witness explicit.

\subsection{Asymptotics and inversion}
For fixed $R$, uniformly in $r$, $\log W_r\le(N-\ell_r)\log(2RQ)$. For a lower bound, only integer distances $d<Q$ contribute negatively after subtracting $(N-\ell_r)\log Q$. Each appears at most twice with multiplicity at most $Q+1$, and $\sum_{d=1}^{Q-1}\log(Q/d)\le Q$. Hence
$\log W\ge(N-Q-1)\log Q-2Q(Q+1)$.
It follows that $\log W=RQ^2\log Q+O_R(Q^2)$, while $\log m=5\log Q+O_{R,D}(1)$. Substitution in \eqref{eq:A2} gives \eqref{eq:12}. For feasible $Q$, $\log(1/\varepsilon)\le4RQ^2\log Q+O(Q^2)$. Corollary~\ref{cor:fixed} ensures $Q\to\infty$; comparison with $Q=a\sqrt{\log(1/\varepsilon)/\log\log(1/\varepsilon)}$ proves \eqref{eq:13} without monotonicity of the exact product $W$.

\section{The two-state gap bound}\label{app:two}
Let $\delta=\norm{p_2-p^2}_\infty$. Conjugation symmetry and odd winding imply $p(-1)=-r$, $r\ge g$. Set $B=L(-1)$ and $M=\exp B$. Cayley--Hamilton gives $\det(p(-1)I-M)=p(-1)^2-p_2(-1)$. If both roots of $B$ are real, this determinant has magnitude at least $r^2$. Otherwise the roots are $\alpha\pm i\beta$ and $\delta\ge|r+e^{\alpha+i\beta}|^2$. In the case $\delta<g^2/4$, this forces $-\tr B<A:=2\log(2/g)$. The sum of all non-null physical rates is at most $-\tr L(-1)$: phase-changing rates enter once and same-phase $\pm1$ jumps twice. Every rate, including one in an inaccessible state, is therefore bounded by $A$.

At each circle point put $m=\one^{\mathsf T}L\pi$, $H=\one^{\mathsf T}L^2\pi-m^2$, and $h_t=(e^{t\lambda_1}-e^{t\lambda_2})/(\lambda_1-\lambda_2)$, extended continuously at repeated roots. The scalar $m$ is a compound-Poisson exponent. Variation of constants in the two-state Cayley--Hamilton ODE gives
\begin{equation}\label{eq:B1}
p_t-e^{tm}=H\int_0^t h_{t-v}e^{vm}\,dv,\qquad p_2-p^2=Hh_1^2.
\end{equation}
Unit-circle contraction implies $\operatorname{Re}\lambda_i\le0$, so the divided-difference integral gives $|h_u|\le u$. Thus $|p-e^m|\le|H|/2$. Since $e^m$ has winding zero, a straight-line homotopy implies $\norm H_\infty\ge2g$. The Laurent degree of $H$ is at most two.

Uniformize with $K(z)=I+L(z)/A$. Its Laurent coefficients are nonnegative and $K(1)$ is stochastic. If $\xi_1,\xi_2$ are its roots, $b_n=(\xi_1^n-\xi_2^n)/(\xi_1-\xi_2)$ is a polynomial with nonnegative coefficients in the entries of $K$: divide the path expansion of $(K^n)_{12}$ by $K_{12}$, then extend the polynomial identity to $K_{12}=0$. Its Laurent range is at most $n-1$ and $0\le b_n(K(1))\le n$. Hence
\begin{equation}\label{eq:B2}
h_1=e^{-A}\sum_{n\ge1}\frac{A^{n-1}}{n!}b_n(K),\qquad
\left|\frac{d}{dk}h_1(e^{ik})\right|\le A,\qquad h_1(1)\ge\frac1{1+A}.
\end{equation}
For the derivative estimate, sum first absolute Laurent moments, bounded by $n(n-1)$. At $z=1$, the generator roots are $0,-u$ with $u\le A$, and $h_1(1)=(1-e^{-u})/u\ge1/(1+A)$. On $0\le k\le\rho:=1/[2(1+A)^2]$, we have $|h_1|\ge1/[2(1+A)]$. Interpolate the degree-four polynomial $z^2H(z)$ at $z_j=e^{ij\rho/4}$, $j=0,\ldots,4$. Since $|z_j-z_l|\ge\rho|j-l|/8$, Lagrange interpolation gives
\begin{equation}\label{eq:B3}
\norm H_\infty\le\frac{2^{17}}{3\rho^4}\max_j|H(z_j)|.
\end{equation}
Each numerator has circle norm at most $16$, and $\sum_{j=0}^4[j!(4-j)!]^{-1}=2/3$. Combining \eqref{eq:B1}--\eqref{eq:B3} with $\norm H_\infty\ge2g$ yields
$\delta\ge3g/[2^{22}(1+A)^{10}]$
in the small-defect case. Together with $\delta\ge g^2/4$ in the other case, this proves \eqref{eq:19}. Finally, $g[1+2\log(2/g)]^{10}\le2\cdot20^{10}$ and $3/(2^{23}20^{10})>2^{-66}$. Repeated roots and zero rates are covered by the polynomial and integral identities above.

\section{The three-state negative-parity floor}\label{app:three}
We exclude a sequence with $p_j(-1)\le-r_0$ and $\Delta_{3,j}\to0$. Models with fewer states may be padded by unreachable states. The proof separates bounded rates, regular fast-state elimination, and a remaining moving Fourier scale. The last case is essential: a reduction valid at each fixed Fourier point is not sufficient for a uniform circle norm.

For $i\ne k$, let $A_{ki}(z)=\sum_{r=-1}^{1}a_{ki}^{(r)}z^r$, $a_{ki}=A_{ki}(1)$, and $a_i=\sum_{k\ne i}a_{ki}$. Write $s_i^\pm$ for same-phase $\pm1$ rates and $d_i=a_i+2(s_i^++s_i^-)$. At parity, $B=L(-1)$ has diagonal $-d_i$, off-diagonal entries $b_{ki}=A_{ki}(-1)$, and $|b_{ki}|\le a_{ki}$.

\subsection{Spectral control and the rate partition}
Set $M=\exp B$, $p=p_1(-1)=-r$, and $e_n=p_n(-1)-p^n$. Cubic Cayley--Hamilton gives $\det(pI-M)=(\tr M)e_2-e_3$, of magnitude at most $4\Delta_3$. If all roots of $B$ are real, this magnitude is at least $r_0^3$. Eventually, therefore, the roots are $-a\pm i\beta$ and $-v$, with $a,v\ge0$, and
\begin{equation}\label{eq:C1}
|\det(pI-e^B)|=(r+e^{-v})|r+e^{-a+i\beta}|^2.
\end{equation}
The six-state parity lift is a real Markov generator, so the classical sector bound~\cite{ref3,ref17} gives $|\beta|\le\sqrt3a$. Along a subsequence, $a\to a_*$, $\beta\to\beta_*$, and $r\to r_*\ge r_0$, where $e^{-a_*}=r_*$ and $\beta_*$ is a nonzero odd multiple of $\pi$. In particular, $a$ is bounded. Put $D_{ik}=d_id_k-b_{ik}b_{ki}\ge d_id_k-a_{ik}a_{ki}\ge0$. For $S=\sum_i d_i=v+2a$,
\begin{equation}\label{eq:C2}
\sum_{i<k}D_{ik}=a^2+\beta^2+2av\le2aS.
\end{equation}
If $S$ stays bounded, rates and preparations have a convergent subsequence. The exact three-sample identities in the limit make $p_1$ an eigenvalue of $\exp L$ at every $z$. It is nonzero, positive at $1$, negative at $-1$, and therefore has odd winding. The lemma in Section~\ref{app:exponential} rules this out.

Otherwise relabel along a subsequence so that $d_1\ge d_2\ge d_3$ and $d_1\to\infty$. Equation~\eqref{eq:C2} bounds each minor by $Kd_1$ for fixed $K$. Either $d_2$ is bounded or $d_2\to\infty$. In the latter case, nonnegative minor bounds imply
\begin{equation}\label{eq:C3}
a_{21}a_{12}\ge d_1(d_2-K),\quad
a_{31}+2s_1\le Kd_1/d_2,\quad a_{32}+2s_2\le K,\quad d_3\le2K,
\end{equation}
where $s_i=s_i^++s_i^-$. For the last inequality, use $D_{12}+D_{13}\ge d_1d_3$, since
$a_{12}a_{21}+a_{13}a_{31}\le d_2(a_{21}+a_{31})\le d_1d_2$.
The signed product $b_{21}b_{12}$ has the same lower bound. Its factors share a sign $\sigma$, with minority-parity masses $O(d_1/d_2)$ and $O(1)$. Arbitrarily disparate fast rates are allowed.

\subsection{Schur limits preserve the entrance}
Separate phase $1$ and write
$L=\begin{pmatrix}-D&v\\u&E\end{pmatrix}$,
where $D=a_1+s_1^+(1-z)+s_1^-(1-z^{-1})$ and $C=E+uv/D$. For bounded $\lambda$, the exact Schur complement is
\begin{equation}\label{eq:C4}
\lambda I-E-\frac{uv}{D+\lambda}
=\lambda\left(I+\frac{uv}{D^2}\right)-C-\frac{\lambda^2uv}{D^2(D+\lambda)}.
\end{equation}
On a chart where $D/d_1$ has a nonzero analytic limit, $u/D$ and $v/D$ are bounded, $C$ converges, $T=\lim(I+uv/D^2)$ is invertible, and $\operatorname{Re}(\tr L/d_1)$ is strictly negative, a fixed resolvent contour around the two bounded roots gives the slow limit. The remaining root has real part at most $-cd_1$ and a bounded projector, the complement of the convergent slow projector. Locally uniformly at fixed $t>0$,
\begin{equation}\label{eq:C5}
\begin{aligned}
p_t&\longrightarrow c\,e^{tG}w,\qquad G=T^{-1}C_0,\\
c&=\one^{\mathsf T}+\lim(v/D),\qquad
w=T^{-1}\bigl[\pi_S+\lim(u/D)\pi_1\bigr].
\end{aligned}
\end{equation}
Block-resolvent inversion and integration of $e^{t\lambda}$ prove this without diagonalizable slow roots. In particular, $w$ need not be normalized and $c$ need not be the all-ones row.

If $d_2$ is bounded, $E$ and $v$ have bounded coefficients. Let $a=\lim a_1/d_1$. For $a>0$, $\operatorname{Re}(D/d_1)\ge a$ on the circle; \eqref{eq:C5} holds on a thin annulus with $T=I$, $c=\one^{\mathsf T}$, and normalization at $1$. For $a=0$, the normalized $D$ has positive real part away from $z=1$ and $u/d_1\to0$. On arcs avoiding $1$, the limit is $\one^{\mathsf T}e^{tE_0}\pi_S$. It extends analytically across $1$ and is nonnegative there at $t=1$, since $E_0(1)$ is Metzler and substochastic. We do not assume tightness or convergence at $z=1$ in this lost-mass case.

If $d_2\to\infty$, \eqref{eq:C3} gives $D/a_1\to1$ on a fixed annulus. The only potentially unbounded coefficients of $C$ are
\begin{equation}\label{eq:C6}
C_{22}=\nu_+(z^2-1)+\nu_-(z^{-2}-1)+R_{22}(z),\qquad
\nu_+=\frac{a_{21}^{(+1)}a_{12}^{(+1)}}{a_1},\quad
\nu_-=\frac{a_{21}^{(-1)}a_{12}^{(-1)}}{a_1}.
\end{equation}
Every remainder entry is bounded analytic on a common annulus. Replacing $D$ by $a_1$ in $A_{21}A_{12}/D$ costs $O(a_{21}a_{12}s_1/a_1^2)=O(1)$. Odd coefficients contain a minority-parity edge and stay bounded; total mass minus $a_{12}$ is $-a_{12}a_{31}/a_1=O(1)$. Equation~\eqref{eq:C3} and the bounded source-$3$ rates bound the other entries.

When $h=\nu_++\nu_-$ stays bounded, the limiting probability Laurent polynomials $F=\lim A_{21}/a_{21}$ and $H=\lim A_{12}/a_{12}$ satisfy $FH=1$: every nonconstant product coefficient vanishes as $a_{12}\to\infty$. Nonnegativity forces $F=z^l$, $H=z^{-l}$, $l\in\{-1,0,1\}$. With $\eta=\lim a_{12}/d_1\in[0,1]$, \eqref{eq:C5} applies with
$T=\operatorname{diag}(1+\eta,1)$,
$c=(1+\eta z^{-l},1)$, and
$w=T^{-1}(\pi_2+z^l\pi_1,\pi_3)^{\mathsf T}$.
The trace limit is $-(1+\eta)$ and the scalar limit is normalized at $1$.

In each regular case, write $\varphi_n=ce^{nG}w$ and $p=\varphi_1$. The identities $\varphi_2=p^2$, $\varphi_3=p^3$ extend across the annulus. The degree-two recurrence from $n=1$ gives $p\det(pI-e^G)=0$. Since $p(-1)=-r_*\ne0$, the determinant vanishes identically; invertibility of $e^G$ makes $p$ nowhere zero. The recurrence from $n=0$ then gives $\det(e^G)(cw-1)=0$, so $cw=1$. In the lost-mass case, nonvanishing upgrades $p(1)\ge0$ to $p(1)>0$. Odd winding and Section~\ref{app:exponential} contradict these regular limits.

\subsection{The remaining moving Fourier layer}
Suppose $h=\nu_++\nu_-\to\infty$ and put $v=\nu_+-\nu_-$. If $|v|/\sqrt h\to\infty$, take a fixed sign $\epsilon$ and use $z=-\exp(iy/(2|v|))$; otherwise take $v/\sqrt h\to b$ and $z=-\exp(iy/\sqrt h)$. On bounded complex $y$ sets, the divergent term in \eqref{eq:C6} tends uniformly to $f(y)=i\epsilon y$ or $f(y)=2iby-2y^2$, respectively. Remainders freeze at parity. Equation~\eqref{eq:C5} gives
\begin{equation}\label{eq:C7}
G(y)=G_0+\frac{f(y)}{1+\eta}E_{11},\qquad
c=(1+\eta\sigma,1),\qquad w=T^{-1}(\pi_2+\sigma\pi_1,\pi_3)^{\mathsf T}.
\end{equation}
The real $G_0$ has roots $-a_*\pm i\beta_*$, so $e^{G_0}=-r_*I$. The $n=1$ limit forces $cw=1$, even if $c,w$ are signed. Uniform defects imply $ce^{2G(y)}w=[ce^{G(y)}w]^2$ for every real $y$. The two-state identity \eqref{eq:B1} becomes $H(y)h_1(G(y))^2=0$. At $y=0$,
$H=-\beta_*^2-(cG_0w+a_*)^2<0$,
so $h_1$ vanishes identically near zero. However,
\begin{equation}\label{eq:C8}
\frac{(\tr G(y))^2}{4}-\det G(y)
=-\beta_*^2+A f(y)+\frac{f(y)^2}{4(1+\eta)^2},
\end{equation}
where $A=((G_0)_{11}-(G_0)_{22})/[2(1+\eta)]$. The entire divided difference vanishes only when this discriminant equals $-\pi^2k^2$ for a nonzero integer $k$. For either $f$, the right side is nonconstant and cannot remain in that discrete set on a neighborhood. This exhausts the countersequences. The infimum is positive on a nonempty admissible class; for an empty class any positive constant works.

\subsection{An analytic exponential eigenvalue has zero winding}\label{app:exponential}
Let $G$ be a finite matrix analytic on an annulus and $p$ a nonzero analytic scalar with $\det(pI-e^G)=0$. Lift $\log p$ to the universal cover. Spectral mapping says that at each point one of the analytic determinants $\det[(\log p+2\pi ik)I-G]$, $k\in\Z$, vanishes. If none vanished identically, their discrete zero sets could not cover an open domain. One therefore vanishes identically. If $\wind(p)\ne0$, continuation around repeated circuits gives infinitely many roots of a finite polynomial at a base point, a contradiction. Finally, conjugation symmetry, $p(1)>0$, and $p(-1)<0$ imply an odd argument change on the upper semicircle; reflection gives odd winding. Schur complements, Riesz projections, and analytic continuation are standard tools. Their application here depends on the positive-rate partition and preservation of the entrance and observation.

\section{The stationary four-state boundary}\label{app:four}
This appendix proves Theorem~\ref{thm:four} for \eqref{eq:23}. Write $h=s$, $M=s^3$, $a=M+h$, $u=hM/a^2$, and $p=h/a$. Let $\alpha_t,\beta_t$ be the slow and fast endpoint laws, with generating functions $b_t,f_t$. Independence gives $\mu_{t,s}=\alpha_t*\beta_t$. Throughout, $s\ge6$, so $p\le1/37$ and $u<1/32$.

\subsection{Smoothing by the actual fast process}
Uniformizing $A_s$ at rate $a$ gives a reset kernel with iid Bernoulli($p$) bits $J_0,J_1,\ldots$, with $J_0$ stationary. For independent $N\sim\Pois(at)$, the exact fast displacement is $Y_t=\sum_{j=1}^N|J_j-J_{j-1}|$. Equal-bit resets are null events. With $\nabla_2=\tau^2-I$, we need
\begin{equation}\label{eq:D1}
\norm{\nabla_2^2\beta_t}_1\le\frac{3\sqrt2}{ht(1-p)^3}\le\frac5{ht}.
\end{equation}

Condition on $N$ and split the indices into $m=\lfloor(N+1)/3\rfloor$ disjoint triples $(J_{3r},J_{3r+1},J_{3r+2})$, $0\le r<m$. Condition on all noncenter bits, including any trailing bits. A zero-boundary triple contributes $|0-J_{3r+1}|+|J_{3r+1}-0|=2J_{3r+1}$. Condition also on centers of the other triples. Let $\mathcal F$ contain this information and $N$. The $K$ remaining centers are independent Bernoulli($p$); every other edge contribution, including between triples, is fixed by $\mathcal F$. Thus
$\Law(Y_t\mid\mathcal F)=\Law(C+2Z\mid\mathcal F)$,
where $C$ is a fixed nonnegative integer and $Z\mid\mathcal F\sim\Bin(K,p)$. Before conditioning on the boundary bits, $K\mid N\sim\Bin(m,(1-p)^2)$ because the triples are disjoint. Figure~\ref{fig:appendixD-conditioning} shows both conditioning levels.

\begin{figure}[tb]
\centering\includegraphics[width=0.78\textwidth]{figureD1_conditioned_bits.pdf}
\renewcommand{\thefigure}{D1}
\caption{The conditional-binomial decomposition. (a) At $N=8$, three disjoint triples contain $K=2$ zero-boundary triples. Squares are bits fixed by $\mathcal F$, including the center of the ineligible triple; circles are the remaining Bernoulli($p$) centers. Solid edges depend on those centers; dashed edges contribute the fixed total $C=2$. Here $Y_t=2+2(J_1+J_7)$. (b) A zero-boundary triple contributes twice its center. Conditional on $\mathcal F$, $K,C$ are fixed; the displayed law of $K\mid N$ applies before boundary conditioning.}\label{fig:appendixD-conditioning}
\end{figure}

For $b_k=\Law(\Bin(k,p))$, let $B\sim\Bin(k+2,p)$, $d=p(1-p)$, and $T=(k+2)p-B$. A score identity gives
\begin{equation}\label{eq:D2}
\frac{\nabla_1^2b_k(j)}{b_{k+2}(j)}
=\frac{T^2+(1-2p)T-(k+2)d}{(k+2)(k+1)d^2},\qquad
\norm{\nabla_1^2b_k}_1\le\frac{\sqrt2}{(k+1)d}.
\end{equation}
The numerator has second moment $2(k+2)(k+1)d^2$, as the sum of ordered products of distinct centered Bernoulli variables. Cauchy--Schwarz gives the bound, including $k=0$. For $K\sim\Bin(m,b)$,
$\E[1/(K+1)]=[1-(1-b)^{m+1}]/[b(m+1)]\le1/[b(m+1)]$.
Use $m+1\ge(N+1)/3$ and $\E[1/(N+1)]\le1/(at)$. Convexity under these positive mixtures proves \eqref{eq:D1}, since $ap=h$ and $3\sqrt2(37/36)^3<5$.

\subsection{Slow cancellation on each parity class}
The exact slow factor is
\begin{equation}\label{eq:D3}
b_t(z)=e^{-\pi t}\left[\cosh(\pi t\sqrt z)+\frac{1+z}{2\sqrt z}\sinh(\pi t\sqrt z)\right].
\end{equation}
The apparent singularity is removable by the entire series. For positive integers $n$, $b_n(-1)=(-e^{-\pi})^n$, $b_n'(-1)=0$, $b_n(1)=1$, and $b_n'(1)=\pi n/2$. Thus $\alpha_n$ and $\alpha_1^{*n}$ have equal mass and first moment on each parity class. Their variances are at most $vn$, where $v=\pi/4+1/8$; explicitly,
$\Var(\alpha_n)=\pi n/4+(1-e^{-2\pi n})/8$.

For laws $\alpha,\gamma$ with common mean $m$ and equal mass and first moment on each parity, choose $c_b\in2\Z+b$ with $|c_b+1-m|\le1$. On that sublattice put $j=(x-c_b)/2$. Telescoping bounds the remainder of $\tau^{2j}-I-j\nabla_2$ by $j(j-1)\norm{\nabla_2^2f}_1/2$. Zeroth- and first-order terms cancel on each parity, and $j(j-1)=((x-c_b-1)^2-1)/4$. Since $\E(X-c_B-1)^2\le2\Var(X)+2$,
\begin{equation}\label{eq:D4}
\norm{(\alpha-\gamma)*f}_1\le
\left[\frac{\Var\alpha+\Var\gamma}{4}+\frac14\right]\norm{\nabla_2^2f}_1.
\end{equation}
Using \eqref{eq:D1} at $t=n\ge2$, the TV contribution of $\beta_n*(\alpha_n-\alpha_1^{*n})$ is at most $(5\pi/16+15/32)/h$. This uses the exact parity cancellations and the finite fast process at arbitrarily late times.

\subsection{The fast factor's own defect}
Use the Banach algebra of absolutely summable Laurent coefficients, with norm $\norm{\cdot}_W$. Define
\begin{equation}\label{eq:D5}
\begin{aligned}
w(z)&=\sqrt{1+4u(z^2-1)},\quad \lambda=\tfrac a2(w-1),\quad \mu=-a-\lambda,\\
C&=\tfrac12\left(1+\frac{1+4u(z-1)}w\right),\quad \eta=C-1.
\end{aligned}
\end{equation}
The series converge in this algebra because $\norm{4u(z^2-1)}_W=8u\le1/4$. Two-state functional calculus gives $f_t=CG_t-\eta H_t$, where $G_t=e^{t\lambda}$, $H_t=e^{t\mu}$, and
\begin{equation}\label{eq:D6}
\eta=(z-1)^2\eta_2,\qquad
\eta_2=\frac{-2u(1-4u)}{w[1+4u(z-1)+w]}.
\end{equation}
The binomial series gives $\norm{w-1}_W\le8u$ and $\norm{w^{-1}}_W\le2/\sqrt3$. The second denominator differs from $2$ by norm at most $16u\le1/2$, so its inverse norm is at most $2/3$. Thus $\norm{\eta_2}_W\le2u$, $\norm\eta_W\le8u$, and $\norm{C^{-1}}_W\le4/3$. Also $\norm\lambda_W\le4au\le a/8$, giving $\norm{H_t}_W\le1$. Since $f_t$ is an actual probability generating function, $\norm{f_t}_W=1$. The identity $G_t=C^{-1}(f_t+\eta H_t)$ then gives $\norm{G_t}_W\le2$ uniformly; positivity of $G_t$ is unnecessary.

The slow one-step masses satisfy $\alpha_1(0)=e^{-\pi}(1+\pi/2)=a_0$ and $\alpha_1(1)>a_0$. Thus $\alpha_1$ is a positive mixture of Bernoulli($1/2$), with weight $b=2a_0$, and another law. Apply \eqref{eq:D2} to the binomial number of Bernoulli summands in $\alpha_1^{*n}$ to obtain $\norm{(z-1)^2b_1^n}_W\le8/[b(n+1)]$. The exact telescoping identity is
\begin{equation}\label{eq:D7}
f_n-f_1^n=\eta(G_n-H_n)-\eta(G_1-H_1)\sum_{j=0}^{n-1}G_{n-1-j}f_1^j.
\end{equation}
After extracting $\eta$, the bracket has norm at most $3+6n$. Transfer $(z-1)^2$ to $b_1^n$ and use $\norm{\eta_2}_W\le2u$, giving $\norm{b_1^n(f_n-f_1^n)}_W\le96u/b$. Its TV contribution is at most $48u/b\le24e^\pi/[(1+\pi/2)s^2]$. Finally,
\begin{equation}\label{eq:D8}
\mu_{n,s}-\mu_{1,s}^{*n}
=\beta_n*(\alpha_n-\alpha_1^{*n})+\alpha_1^{*n}*(\beta_n-\beta_1^{*n}).
\end{equation}
The two contributions prove \eqref{eq:21} uniformly for integer $n\ge2$, without a Fourier-supremum-to-TV inference or time-uniform Poisson limit.

\subsection{Sharp order, winding, and parity}
For fixed $s$, expand the exact leading eigenvalues at $z=e^{ik}$. The asymptotic variance rate is $V=\pi/4+4hM(h^2+M^2)/a^3$, while the time-one variance is $V+\delta$, with
\begin{equation}\label{eq:D9}
\delta=\frac{1-e^{-2\pi}}8-2u(1-4u)(1-e^{-a})>0.
\end{equation}
The common mean rate is $v=\pi/2+2hM/a$. At $k=y/\sqrt n$, centered Fourier transforms of $\mu_{n,s}$ and $\mu_{1,s}^{*n}$ converge to $e^{-Vy^2/2}$ and $e^{-(V+\delta)y^2/2}$. This follows from the two exact spectra at fixed $s$, with exponentially decaying subleading terms. Put $\kappa=1+\delta/V$. The maximum difference is $(\kappa-1)\kappa^{-\kappa/(\kappa-1)}$, giving half that value as a TV lower bound. As $V/s\to4$ and $\delta\to(1-e^{-2\pi})/8$, this proves the lower bound in \eqref{eq:22}. The order is $n\to\infty$ at fixed $s$, then $s\to\infty$.

At parity, $e^{S(-1)}=-e^{-\pi}I$ and $f_1(-1)=q^2+(1-q^2)e^{-a}$, where $q=(M-h)/(M+h)$. This gives the negative-parity limit. The fast factor is zero-free on the unit disk: factor $f_1=Ce^\lambda[1-(\eta/C)e^{\mu-\lambda}]$. Here $|\eta|\le1/4$, $|C|\ge3/4$, and $\operatorname{Re}w>0$, so the final perturbation has magnitude at most $1/3$. Its winding is zero.

For the slow factor put $z=e^{2i\theta}$, $-\pi/2\le\theta\le\pi/2$, and $c=\cos\theta$. Equation~\eqref{eq:D3} becomes
$e^{-\pi}[(1+c)e^{\pi e^{i\theta}}+(1-c)e^{-\pi e^{i\theta}}]/2$.
The first summand dominates strictly in the interior; endpoints have value $-e^{-\pi}$. A continuous argument is $\pi\sin\theta$ plus the argument of $1+[(1-c)/(1+c)]e^{-2\pi e^{i\theta}}$. The latter lies in the right half-plane and starts and ends at zero. The total argument change is $2\pi$, so $\wind(p_{1,s})=1$.

The fast roots satisfy $\operatorname{Re}\lambda\le-(h/2)\sin^2k$ and $\operatorname{Re}\mu\le-a/2$, by the real part of the square root in \eqref{eq:D5}. With $|C|+|\eta|\le2$, $|f_1(e^{ik})|\le2e^{-(h/2)\sin^2k}$. At $z=i$, this yields $0<g(p_{1,s})\le2e^{-s/2}$. For prescribed $0<r_0<e^{-\pi}$, add independent Poisson $+1$ jumps at rate
$d_s=\tfrac12\log(e^{-\pi}f_1(-1)/r_0)\ge0$
for large $s$. This multiplies $p_{t,s}$ by $e^{td_s(z-1)}$, fixes parity at $-r_0$, and preserves the upper bound by convolution contraction. Both variance rates gain $d_s$, which has a finite limit, so the lower asymptotic constant is unchanged. All four states remain charged.

\section{Poisson rounding estimate for the prepared clock}\label{app:clock}
For an integer-mean Poisson variable $N$ of mean $\lambda\ge1$, let $p_d=\Pr(N-\lambda=d)$. The factorial ratio for $1\le d\le\lambda/2$ yields
\begin{equation}\label{eq:16}
\left|\log\frac{p_d}{p_{-d}}\right|\le\frac d\lambda+\frac{4d^3}{9\lambda^2},\qquad
\sum_{d\ge1}d|p_d-p_{-d}|\le\frac{43}{9}.
\end{equation}
For the second bound, use $|a-b|\le(a+b)|\log(a/b)|$ on the central range and the moments $\E(N-\lambda)^2=\lambda$, $\E(N-\lambda)^4=3\lambda^2+\lambda$. This contribution is at most $1+(4/9)(3+1/\lambda)$. On the remaining range, $d\le2d^2/\lambda$ bounds the contribution by $2$. Their sum is at most $43/9$. For \eqref{eq:15}, oddness of $\round(d/q)$ and $|\round(d/q)|\le2|d|/q$ imply $|\E A_n|\le86/(9q)$ and $\E A_n^2\le4n/q$. No limit in $n$ or $q$ is taken in these bounds.

\section{A finite formally verified dependence calculation}\label{app:finite}
Let $B_0,B_1,B_2$ be independent Bernoulli($p$) bits, $0\le p\le1$, and put $A=\mathbf1\{B_0\ne B_1\}$, $B=\mathbf1\{B_1\ne B_2\}$. Let $A'$ be an independent copy of $A$. For $u=p(1-p)$, enumeration on support $\{0,1,2\}$ gives
\begin{equation}\label{eq:24}
\Law(A+B)=(1-3u,2u,u),\qquad
\Law(A+A')=((1-2u)^2,4u(1-2u),4u^2).
\end{equation}
Writing $d=u(1-2p)^2$, their difference is $(d,-2d,d)$, hence
\begin{equation}\label{eq:25}
\TV\bigl(\Law(A+B),\Law(A+A')\bigr)=2p(1-p)(1-2p)^2,\qquad
\Cov(A,B)=p(1-p)(1-2p)^2.
\end{equation}
These are exact finite-event statements. Reset opportunities belong to an internal event kernel, not external reinitialization at observation times. The separate 79-module historical archive \texttt{C153-review-028} includes the accepted declarations \texttt{CXS61Lean3.BitReset.two\_reset\_total\_variation} and \texttt{CXS61Lean3.BitReset.adjacent\_jump\_covariance}. The generating-polynomial identity was formalized for real $z$; this calculation is not a formal continuous-observation-time theorem. It shows how independent reset bits can yield correlated adjacent counts through their shared boundary bit.

\clearpage
\onecolumn
\section*{Formal verification update (24 December 2026)}
This dated update extends the formal-verification record of manuscript v0.11. The theorem numbering and mathematical claims are unchanged.

\begin{itemize}
\item \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000068&version=1}{Palomar Targets v1} covers Theorem~\ref{thm:closure}, Corollary~\ref{cor:fixed}, and the corresponding endpoint total-variation obstruction. The winding obstruction retains the annular analyticity and circle nonvanishing hypotheses.
\item \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000079&version=1}{Palomar Quantitative v1} covers the finite and asymptotic noisy-shift bounds in Theorem~\ref{thm:lower} and the centrally prepared range-one ring in Theorem~\ref{thm:upper}. \href{https://github.com/LeanPool/lean-pool/pull/1220}{Merged Lean Pool PR \#1220} includes the seven selected Targets and Quantitative declarations plus seven companions: four two-reset declarations, the bounded-hidden-state noisy-shift total-variation floor, and two binomial smoothing statements.
\item \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-22-000024&version=1}{Palomar Theorems 5--6 v1} and \href{https://github.com/LeanPool/lean-pool/pull/1493}{merged Lean Pool PR \#1493} cover the original changing-target statements. Theorem~\ref{thm:three} gives a positive lower bound on the maximum of the second and third full-circle Fourier defects for range-one models with at most three hidden states and a fixed strictly negative parity threshold. Theorem~\ref{thm:four} verifies the original stationary four-state family, including winding one, the closing positive modulus gap and the matching inverse-rate bounds in total variation against powers of its own time-one law. The optional Poisson parity adjustment is outside this selection.
\end{itemize}

The venue records cite the \href{https://github.com/VanGogh7777/c153-lean/blob/7a195afa1fa9840493b433cc5f1a84776993ab9d/targets/paper/c153_manuscript_v0_11_finaldraft.pdf}{original v0.11 PDF}. Their mechanical verification applies to the selected Lean declarations.


\clearpage
\begin{thebibliography}{99}
\bibitem{ref1} M. Nakagawa and M. Ueda. \textit{Topological Characterization of Discrete-Time Classical Stochastic Processes: Dual Role of Point-Gap Topology.} arXiv:2605.07231 (2026). \href{https://arxiv.org/abs/2605.07231}{[source]}.

\bibitem{ref2} J. A. Owen, A. Kolchinsky, and D. H. Wolpert. \textit{Number of hidden states needed to physically implement a given conditional distribution.} New Journal of Physics 21, 013022 (2019); corrigendum 22, 019501 (2020). \href{https://doi.org/10.1088/1367-2630/aaf81d}{[source]}.

\bibitem{ref6} M. Zonnios, A. Boyd, and F. C. Binder. \textit{Quantum generation of stochastic processes: spectral invariants and memory bounds.} New Journal of Physics 27(6), 064507 (2025). \href{https://doi.org/10.1088/1367-2630/addc10}{[DOI]}. Consulted arXiv:2412.12812v2 (2026 revision). \href{https://arxiv.org/abs/2412.12812}{[source]}.

\bibitem{ref3} A. N. Gorban, N. Jarman, E. Steur, C. van Leeuwen, and I. Yu. Tyukin. \textit{Leaders do not look back, or do they?} arXiv:1505.01440v2 (2015), Theorem 2.1 and historical references therein. \href{https://arxiv.org/abs/1505.01440}{[source]}.

\bibitem{ref17} E. B. Davies. \textit{Embeddable Markov Matrices.} Electronic Journal of Probability 15, 1474-1486 (2010), Theorem 9 and equations (5)-(6). \href{https://www.maths.tcd.ie/EMIS/journals/EJP-ECP/article/download/733/993.pdf}{[source]}.

\bibitem{ref15} D. Batenkov. \textit{On the norm of inverses of confluent Vandermonde matrices.} arXiv:1212.0172v2 (2012). \href{https://arxiv.org/abs/1212.0172}{[source]}.

\bibitem{ref4} D. Aldous and L. Shepp. \textit{The least variable phase type distribution is Erlang.} Communications in Statistics. Stochastic Models 3(3), 467-473 (1987). \href{https://doi.org/10.1080/15326348708807067}{[source]}.

\bibitem{ref16} S. Janson. \textit{Rounding of discrete variables.} arXiv:2504.06601 (2025). \href{https://arxiv.org/abs/2504.06601}{[source]}.

\bibitem{ref5} K. Prech, G. T. Landi, F. Meier, N. Nurgalieva, P. P. Potts, R. Silva, and M. T. Mitchison. \textit{Optimal Time Estimation and the Clock Uncertainty Relation for Stochastic Processes.} Physical Review X 15, 031068 (2025). \href{https://doi.org/10.1103/rpls-mp8z}{[source]}.

\bibitem{ref12} A. Saumard and J. A. Wellner. \textit{Log-concavity and strong log-concavity: a review.} Statistics Surveys 8, 45-114 (2014), Section 4. \href{https://doi.org/10.1214/14-SS107}{[source]}.

\bibitem{ref7} F. Delebecque. \textit{A Reduction Process for Perturbed Markov Chains.} SIAM Journal on Applied Mathematics 43(2), 325-350 (1983). \href{https://doi.org/10.1137/0143023}{[source]}.

\bibitem{ref8} M. Coderch, A. S. Willsky, S. S. Sastry, and D. A. Castanon. \textit{Hierarchical Aggregation of Singularly Perturbed Finite State Markov Processes.} Stochastics 8, 259-289 (1983). \href{https://willsky.lids.mit.edu/publ_pdfs/41_pub_STOC.pdf}{[source]}.

\bibitem{ref9} S. Bo and A. Celani. \textit{Multiple-scale stochastic processes: decimation, averaging and beyond.} arXiv:1612.04999. \href{https://arxiv.org/abs/1612.04999}{[source]}.

\bibitem{ref10} L. de Moura and S. Ullrich. \textit{The Lean 4 Theorem Prover and Programming Language.} CADE 28 (2021). \href{https://www.microsoft.com/en-us/research/publication/the-lean-4-theorem-prover-and-programming-language/}{[source]}.

\bibitem{ref11} The mathlib Community. \textit{The Lean Mathematical Library.} CPP (2020); arXiv:1910.09336. \href{https://arxiv.org/abs/1910.09336}{[source]}.

\bibitem{ref13} Q. Wang, D. Downey, H. Ji, and T. Hope. \textit{SciMON: Scientific Inspiration Machines Optimized for Novelty.} ACL (2024). \href{https://aclanthology.org/2024.acl-long.18/}{[source]}.

\bibitem{ref14} J. Gottweis et al. \textit{Accelerating scientific discovery with Co-Scientist.} arXiv:2502.18864v2 (2026; first posted 2025). \href{https://arxiv.org/abs/2502.18864}{[source]}.

\bibitem{ref18} J. D. Hunter. \textit{Matplotlib: A 2D Graphics Environment.} Computing in Science \& Engineering 9(3), 90-95 (2007). \href{https://doi.org/10.1109/MCSE.2007.55}{[source]}.

\bibitem{ref19} C. R. Harris et al. \textit{Array programming with NumPy.} Nature 585, 357-362 (2020). \href{https://doi.org/10.1038/s41586-020-2649-2}{[source]}.
\end{thebibliography}
\end{document}